\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=30mm]{geometry}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The Ideal Problem for l-infinity Data and l-one Solutions},pdfauthor={Artem Skvortsov}}
\usepackage{enumitem}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\newcommand{\D}{\mathbb D}
\newcommand{\T}{\mathbb T}
\newcommand{\N}{\mathbb N}
\newcommand{\one}{\mathbf 1}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}

\newcommand{\Cnorm}[1]{\norm{#1}_{\mathcal C}}
\newcommand{\Pp}{\mathcal P}
\DeclareMathOperator{\Id}{Id}
\DeclareMathOperator{\esssup}{ess\,sup}
\allowdisplaybreaks[2]
\title{The Ideal Problem for $\ell^\infty$ Data and $\ell^1$ Solutions}
\author{Artem Skvortsov}
\date{December 11, 2026}
\begin{document}
\maketitle
\begin{abstract}
We present a proof of an ideal theorem for a countable family of bounded analytic functions on the unit disk, with data measured in the pointwise supremum norm and solutions in $H^\infty(\ell^1)$. The hypothesis is a Treil-type integrability condition at the critical exponent two. The argument also yields a quantitative corona theorem for $\ell^\infty$ data. The construction uses a single probability-valued partition with localized Carleson estimates at all thresholds, followed by a skew-symmetric analytic correction.
\end{abstract}

\section*{Introduction}
In connection with the corona theorem, a particularly interesting result was claimed in an unpublished preprint of Uchiyama. Namely, for a family of analytic functions $f=(f_i)$ satisfying
\[
 0<\delta\leq \norm{f(z)}_{\ell^\infty}\leq 1,\qquad z\in\D,
\]
the preprint asserted the existence of a function $g\in H^\infty(\D;\ell^1)$ such that $\sum_i f_i(z)g_i(z)=1$. This result would, in particular, imply the solvability of the corona problem for Banach sequence lattices. It would also imply that, for a Banach space $V$ and a function $f\in H^\infty(\D;V^*)$ satisfying $\norm{f(z)}_{V^*}\geq\delta>0$, there exists a function $g\in H^\infty(\D;V^{**})$ such that
\[
 g(z)(f(z))=1,\qquad z\in\D.
\]
For a long time it remained unclear whether Uchiyama's result was valid. Recently, the author used ChatGPT (Astra) to carry out a verification of the argument. Several errors were indeed identified, but they were subsequently repaired. The same method also makes it possible to address the so-called ideal problem, which was not covered by Uchiyama's work. This is the main subject of the present paper.

\paragraph{Main result.}
\begin{theorem}\label{thm:main}
Let $F_1,F_2,\ldots,\tau$ be holomorphic functions on the unit disk $\D$. Set $M(z)=\sup_j|F_j(z)|$ and assume that $M\leq 1$. Let $\psi:[0,\infty)\to[0,\infty)$ be bounded and nonincreasing, with
\[
 K_\psi=\psi(0)+\int_0^\infty\psi(t)\,dt<\infty.
\]
If, for all $z\in\D$,
\[
 |\tau(z)|\leq M(z)^2\psi\!\left(\log\frac{1}{M(z)^2}\right),
\]
where the right-hand side is defined to be zero when $M(z)=0$, then there exists $G\in H^\infty(\D;\ell^1)$ satisfying
\[
 \sum_{j\geq1}F_j(z)G_j(z)=\tau(z),\qquad
 \sup_{z\in\D}\sum_{j\geq1}|G_j(z)|\leq C K_\psi.
\]
The constant $C$ is absolute. All logarithms are natural.
\end{theorem}

\begin{corollary}[Power condition]
If $|\tau|\leq M^p$ for any real $p>2$, it suffices to take $\psi(t)=\exp(-(p-2)t/2)$. Consequently,
\[
 \norm{G}_{H^\infty(\ell^1)}\leq C\left(1+\frac{2}{p-2}\right).
\]
The exponent $2$ is impossible in general, even for two functions, by Treil's counterexample. The precise reduction to the supremum norm is given in Section~\ref{sec:sharp}.
\end{corollary}

\paragraph{Idea of the proof.}
We construct a partition of the disk with probability weights supported on nearly maximal coordinates. In any Carleson box of length $l$, the mass of the jumps on the part where $M\geq e^{-L}$ is bounded by $CLl$ for every $L\geq1$. A single system of weights works for all $L$. Summation against Treil's weight and one skew-symmetric correction then give an analytic solution.

\section{Common zeros and outline of the construction}
If $F_j\equiv0$ for all $j$, the assertion is trivial. Otherwise the common zeros are discrete. Their multiplicities $m_a$, taken as the minimum over $j$, satisfy the Blaschke condition, since they do not exceed the multiplicities of the zeros of a fixed nonzero member of the family. Let $B$ be the corresponding Blaschke product.

Near each common zero $a$ we have $M(z)\leq C_a|z-a|^{m_a}$ with a single constant for all coordinates. This follows from the maximum modulus principle after division by $(z-a)^{m_a}$ in a small disk. Hence the order of the zero of $\tau$ is at least $2m_a$.

Introduce $\widetilde F_j=F_j/B$ and $\widetilde\tau=\tau/B^2$. Division by an inner factor preserves the $H^\infty$ norm, so $\widetilde M=\sup_j|\widetilde F_j|\leq1$. This can also be seen by dividing by finite partial products and passing to the limit. Away from the zeros,
\[
 |\widetilde\tau|\leq \widetilde M^2\psi\!\left(\log\frac1{|B|^2\widetilde M^2}\right)
 \leq \widetilde M^2\psi\!\left(\log\frac1{\widetilde M^2}\right).
\]
At the zeros themselves, $\widetilde M(a)>0$ and $\widetilde\tau(a)=0$ by the first inequality, because $\psi(t)\to0$ as $t\to\infty$. If $\widetilde G$ solves the modified problem, then $G=B\widetilde G$ solves the original one.

From now on we omit the tildes. We have $M>0$ everywhere. By Cauchy's estimates the family $F_j$ is equicontinuous on compact subsets, and hence $M$ is continuous. The function $u=\log M\leq0$ is continuous and subharmonic. Indeed, the right-hand side of the submean inequality for each $\log|F_j|$ can be bounded above by the mean of $u$, after which one takes the supremum on the left.

\paragraph{Why a local estimate is needed.} When switching between two coordinates $j,k$ whose moduli are comparable to $M$, the analytic correction involves $\tau/(F_jF_k)$. Its modulus is bounded by $C\psi(-2u)$. Thus, for integrable $\psi$, it is sufficient that the Carleson norm of the jump measure restricted to $\{u\geq-L\}$ grow linearly in $L$. An additional factor $L^\alpha$, $\alpha>0$, would yield the power corollaries but would no longer cover the entire class under consideration.

\paragraph{Organization of the proof.} In Sections~2--4 we select indices on circles. In Sections~5--7 we pass to whole cells and obtain the key estimate~\eqref{eq:partition}. For Sections~8--11 it suffices to know \eqref{eq:partition}, \eqref{eq:weighted}, and the geometry of the cuts. The symbols $C,c$ denote absolute positive constants which may change from line to line. The comparisons $\lesssim$ and $\asymp$ allow absolute multiplicative constants.

\section{Transport of distributions between circles}
In this and the following sections, $F$ has no common zeros, $0<M=\sup_j|F_j|\leq1$, and $u=\log M$. Parametrize the circle by $x\in\mathbb R/\mathbb Z$ with measure $dx$. Set
\[
 h_n=2^{-n},\qquad r_n=1-3h_n/4,\qquad z_n(x)=r_ne^{2\pi ix},\quad n\geq1.
\]
For a function $a$ on the disk write $a_n(x)=a(z_n(x))$. For $k<n$, let $P_{kn}$ denote convolution with the Poisson kernel of parameter $r_k/r_n$; use the same notation for the kernel itself. Set $P_{nn}=\Id$. For $k<n<m$ we have
\[
 P_{kn}P_{nm}=P_{km},\qquad P_{kn}a_n\geq a_k
\]
when $a$ is continuous and subharmonic on the disk. The first relation follows from the Fourier coefficients, and the second from the maximum principle in the disk of radius $r_n$. The kernel is symmetric. Thus the same operator transports distributions of indices outward and averages subharmonic functions inward.

At each point $z_n(x)$ let $i_n(x)$ be the first index such that $|F_{i_n(x)}(z_n(x))|>0.99M_n(x)$. Such an index exists. On a fixed circle it is bounded by compactness, since the strict inequalities define an open cover. All selections are measurable.

\paragraph{Rule.} Set $p_1(x)=e_{i_1(x)}$. For $n>1$, first take the distribution $q_n=P_{n-1,n}p_{n-1}$. Transfer all its weight from indices $j$ for which $|F_j(z_n(x))|<0.98M_n(x)$ to $i_n(x)$. This gives $p_n(x)$, a probability vector with only finitely many possible indices on each fixed level. Introduce
\[
 d_1=p_1,\qquad d_n=p_n-q_n\ (n>1),\qquad D_n=\norm{d_n}_1.
\]
We have $D_n\leq2$. For $n>1$ it is twice the transferred mass. The semigroup property gives
\[
 p_n=d_n+\sum_{1\leq k<n}P_{kn}d_k.
\]
The quantity relevant to variation is
\[
 W_n=D_n+\sum_{1\leq k<n}2^{k-n}P_{kn}D_k.
\]
The geometric factor in the last sum will arise when comparing neighboring cells in Section~6.

\section{A local estimate for index changes}
\begin{lemma}\label{lem:local}
For every arc $I$ of length $l>0$, every $L\geq1$, and the first $a\geq1$ such that $h_a\leq l$,
\begin{equation}\label{eq:local}
 \sum_{n\geq a}\int_{I\cap\{u_n\geq-L\}}W_n\,dx\leq CLl.
\end{equation}
The estimate holds for a single fixed sequence $p_n$ for all $L$.
\end{lemma}
We first prove it for $D_n$.

\paragraph{Losses at the ends of the arc.} For $k<n$ we have $1-r_k/r_n\asymp h_k$. From the explicit kernel formula, where $|t|$ denotes distance to zero on the circle,
\[
 P_{kn}(t)\asymp\frac{h_k}{h_k^2+|t|^2}.
\]
If $k\geq a$, then
\[
 \int_I\int_{\T\setminus I}P_{kn}(x-y)\,dy\,dx\leq E_k,
 \qquad E_k=Ch_k(1+\log(l/h_k)).
\]
Indeed, translating the arc by $t$ moves out of it a set of length at most $\min(l,2|t|)$. Integration gives the estimate, including the case of the entire circle. Summation over $k$ gives $\sum_{k\geq a}E_k\lesssim l$.

\paragraph{Increment.} For $A\geq1$, take the bounded subharmonic functions
\[
 v_j=(\log|F_j|+A+1)_+,\qquad 0\leq v_j\leq A+1.
\]
At zeros we set the value to zero. Write $v_{j,n}=v_j\circ z_n$ and $B_n=\sum_j p_{n,j}v_{j,n}$. Transferring weight does not decrease the pairing. When $u_n\geq-A$, the new coordinate contributes at least $\log(0.99/0.98)$ more than any discarded coordinate, even when the lower truncation is active. Thus, for $n>a$,
\[
 cD_n\one_{\{u_n\geq-A\}}\leq B_n-\sum_j q_{n,j}v_{j,n},
 \qquad c=\tfrac12\log(0.99/0.98).
\]
Expanding the convolution, retain only the source points $y\in I$ and extend the integral over destination points to the whole circle. Since $\sum_jp_{n-1,j}=1$, the loss is at most $(A+1)E_{n-1}$. By subharmonicity,
\begin{align*}
 \int_I\sum_jq_{n,j}v_{j,n}\,dx+(A+1)E_{n-1}
 &\geq\int_I\sum_jp_{n-1,j}P_{n-1,n}v_{j,n}\,dy\\
 &\geq\int_I B_{n-1}\,dy.
\end{align*}
Now sum over $n$. The remaining contribution from $B_n$ is at most $(A+1)l$, and the endpoint losses are $O((A+1)l)$. At the first level use $D_a\leq2$. This gives \eqref{eq:local} with $D_n$ in place of $W_n$ for every $L=A$.

\section{Contribution of earlier changes at later levels}
For $k<a$ use only $P_{kn}D_k\leq2$. The integral of these terms in \eqref{eq:local} is bounded by
\[
 2l\sum_{n\geq a}\sum_{1\leq k<a}2^{k-n}\leq4l.
\]
Now fix $m\geq1$, let $k\geq a$ and $n=k+m$, and estimate
\[
 T_{kn}=\int_{I\cap\{u_n\geq-L\}}P_{kn}D_k\,dx.
\]
The contribution of source points $y\notin I$ is at most $2E_k$. The contribution of points $y\in I$ with $u_k(y)\geq-2L$ is at most $\int_{I\cap\{u_k\geq-2L\}}D_k$. The sum of these estimates over $k$ is bounded by $CLl$ by Section~3. It remains to consider
\[
 u_k(y)<-2L,\qquad u_n(x)\geq-L.
\]
Here the earlier change cannot be estimated by its own cost. Introduce the continuous subharmonic function
\[
 b=(1+u/(2L))_+,\qquad 0\leq b\leq1.
\]
At the source point $b_k(y)=0$, whereas at the destination $b_n(x)\geq1/2$. Consequently, for such $y$,
\[
 D_k(y)\int_{\{u_n\geq-L\}}P_{kn}(x-y)\,dx
 \leq4\big(P_{kn}b_n(y)-b_k(y)\big).
\]
The right-hand side is nonnegative for all $y$. By symmetry of the kernel and $0\leq b_n\leq1$,
\[
 \int_I P_{kn}b_n\,dy\leq\int_I b_n\,dx+E_k.
\]
Extending the integral in $y$ to all of $I$, we obtain for the remaining contribution the bound
\[
 4\left(\int_I b_{k+m}\,dx-\int_I b_k\,dx+E_k\right).
\]
When summing from $k=a$ to $K$, the differences contribute at most $ml$, since at most $m$ positive integrals remain. Hence
\[
 \sum_{k\geq a}T_{k,k+m}\leq C(L+m)l.
\]
Multiply by $2^{-m}$ and sum over $m\geq1$. Together with Section~3 this proves Lemma~\ref{lem:local}. All sums may first be taken over finitely many levels. For the infinite sums on the left, monotone convergence applies.

\section{When a single index is suitable throughout a cell}
For an arc $I$, set $Q(I)=\{re^{2\pi ix}:x\in I,\ 1-r\leq|I|\}$ in the open disk. For a positive measure $\nu$ write $\Cnorm{\nu}=\sup_I\nu(Q(I))/|I|$. We include closed arcs and the entire circle. We shall need the standard consequence of Green's formula
\begin{equation}\label{eq:laplace}
 \Cnorm{(1-|z|)\Delta v}\leq CA
 \qquad(-A\leq v\leq0,\ v\text{ subharmonic}).
\end{equation}
Here $\Delta$ is the usual distributional Laplacian, and $\Delta v$ is a positive measure. For a smooth function on the closed disk, integrate against $(1-|z|^2)\chi$, where $0\leq\chi\leq1$ equals one on a box of length $l<1/4$ and is supported in the doubled box, with derivatives of orders one and two bounded by $C/l$ and $C/l^2$. The Laplacian of the product is $O(1/l)$ on an area of order $O(l^2)$, and its normal derivative is bounded on an arc of length $O(l)$. For larger boxes take $\chi=1$. The general case follows by dilation and smoothing with the same bounds, passing to the limit against test functions inside the disk and slightly enlarging the box.

When checking conditions, include the boundary of the cell. For a compact cell $V$, set $L_V=\max(1,-\max_V u)$. Call $V$ good if both of the following hold:
\begin{enumerate}[label=\arabic*.]
 \item $u\geq-10L_V$ on $V$.
 \item If $|F_j|\geq0.98M$ at some point of $V$, then $|F_j|\geq M/2$ throughout $V$.
\end{enumerate}

\begin{lemma}\label{lem:bad}
Let $D\subset\D$ be a closed disk and suppose that $V$ lies in the concentric disk of half its radius. If $V$ is not good and $L\geq L_V$, then, for an absolute $\gamma>0$,
\begin{equation}\label{eq:bad}
 (\Delta v_L)(D)\geq\gamma,\qquad v_L=\max(u,-20L).
\end{equation}
\end{lemma}
\begin{proof}
Map $D$ onto the unit disk by a similarity. The mass of the Laplacian is invariant under this transformation. Let $H$ be the harmonic extension of the boundary values of $v_L$ on this disk. Then $u\leq v_L\leq H\leq0$. At a point where $u$ attains its maximum on $V$, we have $H\geq-L_V$. By Harnack's inequality for $-H$, throughout the disk $|z|\leq1/2$ we have $H\geq-9L_V$, since comparison of each of two points with the center gives a factor of three.

\subsection{Normalization and subdivision}
By the Riesz representation formula, the mean of $H-v_L$ over $|z|\leq1/2$ is at most $C(\Delta v_L)(D)$. Indeed, the Green function with pole $w$ is bounded above by $\log(2/|z-w|)$, and the integral of this function over the disk of half the radius is bounded uniformly in $w$. If the mass is less than a sufficiently small $\gamma$, there is a point where $H-v_L<10^{-5}$. At that point $v_L=u$, since $H+20L\geq11L$.

Choose a holomorphic function $A$ with $\operatorname{Re}A=H$. All functions $f_j=F_je^{-A}$ are bounded in modulus by one. At the point just found, some $|f_j|>0.9999$. The pseudohyperbolic distance between any two points in $|z|\leq1/2$ is at most $4/5$. Hence by the Schwarz--Pick lemma, throughout this disk,
\[
 Me^{-H}\geq\frac{0.9999-0.8}{1-0.8\cdot0.9999}>0.99.
\]
It follows that $u\geq-9L_V+\log(0.99)\geq-10L_V$. If $|F_i|\geq0.98M$ at some point of $V$, then $|f_i|>0.97$ there. The same inequality with $0.97$ gives $|f_i|>1/2$ throughout $V$. Thus $|F_i|\geq M/2$. Both conditions in the definition hold, which proves \eqref{eq:bad}.
\end{proof}

\paragraph{Cells.} In the outer part of the disk, take the annuli $h_n/2\leq1-r\leq h_n$, $n\geq1$. Divide each angularly into arcs $J$ of normalized length $h_n/64$. The arcs at each level begin at $jh_n/64$, $j\in\mathbb Z$. Denote the base cell above $J$ by $V(n,J)$.

Bisect every bad cell in both the angular and radial directions, and leave every good cell unchanged. At subdivision depth $s\geq0$ write $t=2^{-s}h_n$. Half the radial thickness is $t/4$, and half the angular length in radians is $\pi t/64$. Their sum is less than $0.3t$. Thus we may use the disk $D_V$ of radius $0.6t$ centered at the midpoint of the cell in both coordinates. For $s=0$ the depth of the center is $0.75h_n$, and for $s\geq1$ it is at least $h_n/2$. In all these disks, $1-|z|\asymp h_n$.

Cut the inner disk $|z|\leq1/2$ by a grid of squares of side $1/32$, discarding pieces of zero area. Further subdivide bad pieces of squares into four using the same grid. For side length $t$, use a disk of radius $2t$ centered at the center of the square. It lies inside the unit disk and satisfies the condition of Lemma~\ref{lem:bad}.

\subsection{Total length of new boundaries}
Cells are regarded as closed when checking the conditions. Values are assigned on their interiors. On any compact subset, $M$ is bounded away from zero and all $F_j$ are equicontinuous by Cauchy's estimates. Thus sufficiently small cells on a compact subset are good in both respects. Indeed, the ratios $|F_j|/M$ are equicontinuous there, uniformly in $j$, and $u$ is uniformly continuous. Oscillations of these quantities smaller than $0.1$ suffice for both conditions. Hence in each annulus and in the inner disk the process terminates after finitely many steps. The resulting partition is locally finite in the open disk.

For terminal cells resulting from at least one subdivision, choose a unit vector $e_j$ such that $|F_j|>0.99M$ at some point of the cell. In the inner disk do this also for pieces that have not been subdivided. By the definition of a good cell, such a choice ensures $|F_j|\geq M/2$ on the closure.

\begin{lemma}\label{lem:length}
Set $S_L=\{u\geq-L\}$, $L\geq1$. In a box $Q(I)$ of length $l$, the sum of the lengths of those portions of the boundaries of subdivided terminal cells which lie in $S_L\cap Q(I)$ is at most $CLl$. The same bound holds when all sides of inner cells on this set are included.
\end{lemma}
\begin{proof}
For each outer cell under consideration that was obtained by subdivision, take its immediate parent $V$. It is bad, meets $Q(I)$ and intersects $S_L$, so $L_V\leq L$. The sum of the perimeters of all its children is bounded by $Ct$. By \eqref{eq:bad} this is at most
\[
 C2^{-s}\int_{D_V}(1-|z|)\,d(\Delta v_L)(z),
 \qquad t=2^{-s}h_n.
\]
Here $s$ is the depth of the parent. At any fixed depth $s$, the disks have bounded overlap. Within one annulus this follows from the grid spacing and $r\geq1/2$ for the centers; between annuli it follows from $1-|z|\asymp h_n$ in each disk. All relevant disks lie in a box above a concentric enlargement of $I$ by an absolute factor, since $h_n\leq2l$ and their diameters are at most $Ch_n$. If necessary, take the whole disk. Then \eqref{eq:laplace} bounds the cost by $C2^{-s}Ll$. Sum over $s$.

For inner cells we must have $l\geq1/2$. At depth $s$, $t=2^{-s}/32$, the disks have bounded overlap, and $1-|z|\gtrsim1$ on them. The same bound follows from \eqref{eq:laplace} for the whole disk. The initial grid in the inner disk has bounded total length. This proves the lemma.
\end{proof}

\section{Comparison of neighboring cells}
It remains to assign vectors to good base cells in the outer annuli. On $V(n,J)$ take
\[
 p_V=\frac1{|J|}\int_J p_n(x)\,dx.
\]
If $p^V_j>0$, index $j$ had positive weight at some point of the arc of radius $r_n$. At that point $|F_j|\geq0.98M$, so $|F_j|\geq M/2$ throughout the closure. The vectors of all cells have finite support.

\begin{lemma}\label{lem:neighbors}
If two such base cells $V(n,J)$ and $V(m,K)$ have a common side of positive length and $n\leq m$, then $m=n$ or $m=n+1$, and
\begin{equation}\label{eq:neighbors}
 h_n\norm{p_V-p_{V'}}_1\leq C\left(\int_J W_n\,dx+\int_K W_m\,dx\right),
\end{equation}
where $V'=V(m,K)$.
\end{lemma}
\begin{proof}
For $x\in J$, $x'\in K$ we have $|x-x'|\leq Ch_n$. For $k<n$ and every $y$,
\begin{equation}\label{eq:kernel}
 |P_{kn}(x-y)-P_{km}(x'-y)|\leq C2^{k-n}P_{kn}(x-y).
\end{equation}
Indeed, for
\[
 P_\rho(t)=\frac{1-\rho^2}{1-2\rho\cos(2\pi t)+\rho^2},
\]
both partial derivatives of $\log P_\rho(t)$ with respect to $\rho,t$ are bounded in modulus by $C/(1-\rho)$. This also follows by writing the denominator as $|1-\rho e^{2\pi it}|^2$. In passing between the two kernels, the change in parameter and the shift are $O(h_n)$, while $1-\rho\asymp h_k$ throughout the intervening range. The difference of the logarithms is bounded in modulus by $Ch_n/h_k$. Since this ratio is bounded, we obtain \eqref{eq:kernel}.

In the expansion of Section~2, estimate all terms with $k<n$ by \eqref{eq:kernel} after multiplying by $D_k(y)$ and integrating. If $m=n$, the remaining terms are $D_n(x)+D_n(x')$. If $m=n+1$, the remainder is at most
\[
 D_n(x)+P_{n,n+1}D_n(x')+D_{n+1}(x').
\]
The second term occurs in $W_{n+1}$ with coefficient $1/2$. In both cases the distance between the vectors is bounded by $C(W_n(x)+W_m(x'))$. Averaging over $J\times K$ gives \eqref{eq:neighbors}, since both lengths are comparable to $h_n$.
\end{proof}

\section{A single labeling for all thresholds}
On the interior sides of the partition, define the positive measure
\[
 d\sigma=\norm{p_V-p_{V'}}_1\,|dz|,
\]
where $V,V'$ are the two adjoining cells. Sides are split at every vertex and counted once. Vertices carry no mass. Here $|dz|$ denotes Euclidean arclength.

\begin{lemma}\label{lem:partition}
The labeling constructed above satisfies, simultaneously for every $L\geq1$,
\begin{equation}\label{eq:partition}
 p^V_j>0\ \Longrightarrow\ |F_j|\geq M/2\ \text{on }V,
 \qquad \Cnorm{\one_{S_L}\sigma}\leq CL.
\end{equation}
\end{lemma}
\begin{proof}
The first condition has already been checked. In a box $Q(I)$ of length $l$, all sides adjoining at least one subdivided cell or inner cell are accounted for by Lemma~\ref{lem:length}, since the distance between probability vectors is at most two.

Consider the remaining sides meeting $S_L\cap Q(I)$. For each of the two base cells $V(n,J)$ we have $h_n\leq2l$ and $L_V\leq L$. Hence $u_n(x)\geq-10L$ for every $x\in J$. All these arcs lie in one concentrically enlarged arc $I'$ of length $\min(1,4l)$. The length of a common side is at most $Ch_n$. Apply \eqref{eq:neighbors} and sum. Each base cell has a bounded number of base neighbors, including two possible neighbors in the next annulus. We obtain the bound
\[
 C\sum_{n:\,h_n\leq|I'|}\int_{I'\cap\{u_n\geq-10L\}}W_n\,dx
 \leq C'Ll
\]
by Lemma~\ref{lem:local}. This proves \eqref{eq:partition}.
\end{proof}

\paragraph{Consequence.} With $w(z)=\psi(-2u(z))$, we obtain
\begin{equation}\label{eq:weighted}
 \Cnorm{w\sigma}\leq C\left(\psi(0)+\int_0^\infty\psi(t)\,dt\right).
\end{equation}
Indeed, on $-u\leq1$ use $\psi(0)$ and $L=1$. For $2^j<-u\leq2^{j+1}$, $j\geq0$, take $L=2^{j+1}$ and bound the weight by $\psi(2^{j+1})$. The series converges because
\[
 2^j\psi(2^{j+1})\leq\int_{2^j}^{2^{j+1}}\psi(t)\,dt.
\]
It is precisely here that integrability of Treil's function is used.

\section{Strong boundary trace}
On each terminal cell $V$, set
\[
 a^V_j(z)=\frac{p^V_j}{F_j(z)},\qquad A^V_j(z)=\tau(z)a^V_j(z).
\]
If the numerator $p^V_j$ is zero, both functions are defined to be identically zero. The remaining denominators are bounded away from zero on the closed cell. Thus the functions are holomorphic in a neighborhood of the cell. In every cell, including its traces on the sides,
\begin{equation}\label{eq:localA}
 \sum_j F_j a^V_j=1,\qquad \norm{a^V}_1\leq2/M,\qquad
 \norm{A^V}_1\leq2Mw\leq2\psi(0).
\end{equation}
Fix $F_{j_0}\not\equiv0$. By the uniqueness theorem, its radial limit is nonzero almost everywhere. On almost every ray all $F_j$ and $\tau$ have limits, and for $r$ sufficiently close to one, $M(r\zeta)\geq e^{-L}$ for some integer $L\geq1$ depending on the ray. For each such integer, by \eqref{eq:partition} the total mass of $\one_{S_L}\sigma$ is finite.

Integrate over the directions the sum of the norms of the jumps of the labeling crossed in $S_L$ for $r>1/2$. Radial sides and vertices give only a countable exceptional set of directions; on circular arcs $|dz|=2\pi r\,dx$. Therefore the integral is at most $C\sigma(S_L)$. By Tonelli's theorem and the countability of the set of possible $L$, on almost every ray the sum of the jumps from some radius to the boundary is finite. Consequently,
\[
 p(r\zeta)\longrightarrow p^*(\zeta)\ \text{in }\ell^1,\qquad
 p_j^*\geq0,\qquad\sum_j p_j^*=1.
\]
On the circular cuts we may take the inner trace.

If $p_j^*>0$, then sufficiently close to the boundary $|F_j|\geq e^{-L}/2$ along the given ray. Hence $A_j$ has a radial limit. If $p_j^*=0$, the bound $|A_j|\leq2\psi(0)p_j$ gives a zero limit. The same majorant controls the tails in the $\ell^1$ norm. Denote the resulting limit by $A^*$. Then almost everywhere
\[
 F_j^*A_j^*=\tau^*p_j^*,\qquad \sum_j F_j^*A_j^*=\tau^*,\qquad
 \norm{A^*}_1\leq2\psi(0).
\]
No interchange of the supremum over $j$ and the radial limit has been used. Norm convergence is essential here, since the coordinatewise limit of probability vectors may have zero sum.

\section{A skew-symmetric matrix of measures}
Orient each interior side arbitrarily. Denote by $l,r$ the left and right cells when moving along the orientation. On this side define
\[
 d\lambda_{jk}=\tau(a^r_j a^l_k-a^l_j a^r_k)\frac{dz}{2\pi i}.
\]
Reversing the orientation changes the signs of both factors. The matrix is skew-symmetric. For active indices on either side, $|F_j|\geq M/2$, whence
\[
 \norm{a^r-a^l}_1\leq2M^{-1}\norm{p^r-p^l}_1.
\]
Writing the difference of the tensors as $(a^r-a^l)\otimes a^l-a^l\otimes(a^r-a^l)$ and applying \eqref{eq:localA}, we obtain
\begin{equation}\label{eq:measure}
 \nu:=\sum_{j,k}|\lambda_{jk}|\leq C\frac{|\tau|}{M^2}\sigma
 \leq Cw\sigma,\qquad \Cnorm{\nu}\leq CK_\psi.
\end{equation}
In particular, the sum of the total variations is finite. By the identity in \eqref{eq:localA},
\[
 \sum_k F_k\,d\lambda_{jk}=(A^r_j-A^l_j)\frac{dz}{2\pi i}.
\]

\paragraph{Moments.} For every analytic polynomial $P$,
\begin{equation}\label{eq:moments}
 \int_\T \zeta P(\zeta)A_j^*(\zeta)\,dm(\zeta)
 =\sum_k\int_\D P F_k\,d\lambda_{jk},
\end{equation}
where $dm$ denotes normalized arclength. Indeed, truncate the partition at the circle of radius $R=1-h_n$. This circle consists of cell sides. Sum the zero integrals of $PA_j\,dz/(2\pi i)$ over the positively oriented boundaries of the cells inside it. The sum is finite. On an interior side the contribution is $A^l_j-A^r_j$, so after transferring it to the right-hand side the sign agrees with the formula for $\lambda$.

On the outer circle take the inner values. In the parametrization $z=R\zeta$, the factor $dz/(2\pi i)$ equals $R\zeta\,dm$. As $n\to\infty$, apply \eqref{eq:localA} and Section~8 on the left, and \eqref{eq:measure} on the right, initially counting only sides strictly inside the circle. This proves \eqref{eq:moments}.

\section{Correction with summable coefficients}
For a finite family $f_\alpha\in H^\infty$ and a positive Carleson measure $\nu$, we need the estimate with an absolute constant
\begin{equation}\label{eq:embedding}
 \int_\D\max_\alpha|f_\alpha|\,d\nu
 \leq C\Cnorm{\nu}\int_\T\max_\alpha|f_\alpha^*|\,dm.
\end{equation}
Let $g=(\max_\alpha|f_\alpha^*|)^{1/2}$. By subharmonicity of $|f_\alpha|^{1/2}$, the integrand on the left is bounded above by the square of the Poisson integral $\Pp g$. For $z=r\zeta$, we have $\Pp g(z)\leq C\mathcal M g(\xi)$ for every $\xi$ in the arc of length $1-r$ centered at $\zeta$, where $\mathcal M$ is the Hardy--Littlewood maximal operator. This estimate follows by summing the kernel over doubling arcs with coefficients $O(2^{-k})$. Thus the set $\{\Pp g>s\}$ is contained in the boxes over the components of $\{\mathcal M g>s/C\}$. Apply the definition of the Carleson norm and integrate against $2s\,ds$. The $L^2$ boundedness of $\mathcal M$ gives \eqref{eq:embedding}.

Consider the test functions $\zeta f^*$, where $f=(f_{jk})$ is a matrix with only finitely many nonzero entries in $H^\infty$. Define on these tests the linear functional
\[
 \Lambda(\zeta f^*)=\sum_{j,k}\int_\D f_{jk}\,d\lambda_{jk}.
\]
Boundary values uniquely determine the analytic functions. By \eqref{eq:measure} and \eqref{eq:embedding}, the norm of the functional in $L^1(\T;c_0(\N^2))$ is at most $CK_\psi$. Extend it by Hahn--Banach to the whole space. Then
\begin{equation}\label{eq:HB}
 \int_\T\zeta\sum_{j,k}f_{jk}^*b_{jk}\,dm=\Lambda(\zeta f^*),
 \qquad \esssup_{\T}\sum_{j,k}|b_{jk}|\leq CK_\psi.
\end{equation}
Indeed, take the $L^\infty$ representative of the restriction of the extended functional to each coordinate. On an arbitrary finite set of coordinates, substitute the indicator of a measurable set with phases conjugate to the phases of the representatives. This yields the essential supremum estimate for the finite sum of moduli. Pass to the limit over increasing squares of indices. Since $\lambda_{jk}=-\lambda_{kj}$, replacing $b$ by $(b-b^{\mathsf T})/2$ preserves \eqref{eq:HB}. Henceforth $b$ is skew-symmetric.

\section{Completion of the proof}
On the circle set
\[
 g_j=A_j^*-\sum_k b_{jk}F_k^*.
\]
From \eqref{eq:localA}, \eqref{eq:HB}, and skew-symmetry, almost everywhere
\[
 \sum_j|g_j|\leq CK_\psi,\qquad\sum_j F_j^*g_j=\tau^*.
\]
Absolute convergence of the double sum follows from
\[
 \sum_{j,k}|b_{jk}|\,|F_j^*F_k^*|\leq CK_\psi.
\]
In \eqref{eq:HB}, substitute $PF_k$ in position $(j,k)$ and sum over $k$. By \eqref{eq:measure}, \eqref{eq:moments}, and \eqref{eq:HB},
\[
 \int_\T\zeta P(\zeta)g_j(\zeta)\,dm(\zeta)=0
\]
for every analytic polynomial $P$. Both interchanges of summation and integration are justified by the finiteness of the total variations and the boundary estimate in \eqref{eq:HB}.

All negative Fourier coefficients of $g_j$ vanish. Therefore its Poisson integral $G_j$ is holomorphic and bounded. Positivity of the kernel gives
\[
 \sum_j|G_j(z)|\leq\Pp\!\left(\sum_j|g_j|\right)(z)\leq CK_\psi.
\]
The function $G$ is holomorphic in the $\ell^1$ norm. For example, Cauchy's formula on any interior circle gives a common geometric bound for the norms of the Taylor coefficients of the finite projections. By monotonicity it remains valid for the full series. Finally, each $F_jG_j$ is the Poisson integral of $F_j^*g_j$. Sum under the integral using the majorant $\sum_j|g_j|$. We obtain
\[
 \sum_j F_j(z)G_j(z)=\Pp[\tau^*](z)=\tau(z).
\]
Together with Section~1, this proves Theorem~\ref{thm:main}.\hfill\(\square\)

\begin{corollary}[Corona theorem]
If $M\geq\delta>0$, take $\tau=1$ and
\[
 \psi(t)=\delta^{-2}\one_{[0,\,2\log(1/\delta)]}(t).
\]
Then the solution satisfies
\[
 \norm{G}_{H^\infty(\ell^1)}\leq C\delta^{-2}(1+\log(1/\delta)).
\]
\end{corollary}
This estimate follows from the same argument, without a prior application of the corona theorem. It improves the rough power estimate in the earlier reconstruction of Uchiyama's Theorem~1.2.

\section{Sharpness and relation to earlier results}\label{sec:sharp}
\paragraph{Why the exponent two is excluded.} By Theorem~1.1 of Treil~\cite{treil-estimates}, there are $f_1,f_2,f\in H^\infty$ with $|f|\leq |f_1|+|f_2|$ such that $f^2$ does not belong to the ideal $(f_1,f_2)$. Put $A=\max(1,\norm{f_1}_\infty,\norm{f_2}_\infty)$ and take
\[
 F_1=f_1/A,\quad F_2=f_2/A,\quad F_j=0\ (j>2),\quad
 \tau=f^2/(4A^2).
\]
Then $|\tau|\leq M^2$. Any solution would yield $f^2=4A(f_1G_1+f_2G_2)$, which is impossible. This also excludes smaller positive exponents.

\paragraph{Relation to known results.} The condition on $\psi$ comes from Theorem~0.1 of Treil~\cite{treil-ideal}, where the data are measured in the Hilbert space norm. Theorem~1 of \cite{skvortsov} concerns $q$-concave lattices for finite $q$. For $\ell^\infty$ the concavity estimate fails on the first $N$ unit vectors, since $N^{1/q}$ is unbounded as $N$ grows. The present proof uses the pointwise supremum directly. The replacement of the Hilbert space norm by the supremum norm is not an automatic consequence of Treil's theorem.

\section*{Declaration on the use of artificial intelligence}
The author declares that the text of this preprint and the theorems stated in it were obtained with the aid of artificial intelligence. The results and arguments have been partially checked, including with the Lean proof assistant. The manuscript will nevertheless undergo further critical examination and be rewritten by the author. The author takes full responsibility for the correctness of the results and is confident that they are true.

This manuscript has not undergone independent peer review or complete formal verification in Lean. Earlier formalizations of individual corona lemmas do not directly apply to the present manuscript.

\end{document}